\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{tikz}
\definecolor{ink}{HTML}{18476A}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Exact simultaneous approximation exponents for lacunary sequences of rational powers},
  pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\dist}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\e}{\mathrm e}
\newcommand{\st}{v_{\ast}}
\newcommand{\HH}{\mathcal H}
\newcommand{\decl}[1]{\texttt{\small #1}}
\title{\bfseries Exact simultaneous approximation exponents\\ for lacunary sequences of rational powers}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 24 December 2026\\[2pt]\small \href{https://doi.org/10.5281/zenodo.25584560}{doi:10.5281/zenodo.25584560}\enspace$\cdot$\enspace\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\begin{document}
\maketitle
\begin{abstract}
For an integer \(g\ge2\) and a rational \(x>1\), let \(R_x(t)\) be
the least positive integer \(q\) for which every \(qx^{-g^i}\), starting
at \(i=0\), lies within \(\e^{-t}\) of an integer. We compute the limit
of \(\log R_x(t)/t\) along every sequence \(t=vg^j\log a\), where \(v>0\)
and \(a\) is the numerator of \(x\) in lowest terms. As a function of
\(\log v\), the limit has period \(\log g\) and one jump of size one
per period. The value at the jump is the smaller one. The full set of
limit points as \(t\to\infty\) is an explicit interval
\([\kappa,\kappa+1]\). The ordinary and uniform approximation exponents
are the reciprocals of its endpoints. The lower bound uses a single
exchange of linear forms at the primes dividing \(a\). The results are
formalized in Lean~4.
\par\smallskip
{\footnotesize\noindent\textit{2020 Mathematics Subject Classification.} 11J13, 11J87.\par
\par}
\end{abstract}

\section{The return problem}

Let \(x=a/b>1\) with \(a,b\) coprime positive integers, and let
\(\dist y\) denote the distance to the nearest integer. For \(b>1\),
Mahler \cite[Theorem~2]{mahler} proved that \(\dist{x^n}<\e^{-\varepsilon n}\)
has only finitely many positive integer solutions \(n\) for each
\(\varepsilon>0\). For the inverse powers a different question arises.
Every finite list has a common denominator. How large a multiplier
is needed to approximate the entire sequence at once?

Fix an integer \(g\ge2\) throughout and write \(c=g-1\).
For \(q\in\N=\{1,2,\ldots\}\) and real \(t>0\) put
\[
 E_x(q)=\sup_{i\ge0}\dist{qx^{-g^i}},\qquad
 R_x(t)=\min\{q\in\N:E_x(q)\le\e^{-t}\},\qquad
 F_x(t)=\frac{\log R_x(t)}t .
\]
Once \(qx^{-g^i}<1/2\), the distances are positive and decrease to zero.
Thus \(E_x(q)\) is a positive maximum. Section~\ref{sec:phase} proves
existence of the minimum at every precision.

The location of the jump depends on the base through \(\sigma=\log x/\log a\).
Put \(s_j=(cj+g)/g^{j+1}\) for \(j\ge0\). Then \(s_0=1\),
\(s_j-s_{j+1}=c^2(j+1)/g^{j+2}>0\), and \(s_j\to0\).
Choose an integer \(L\ge0\) with \(s_{L+1}\le\sigma\le s_L\). Set
\begin{equation}\label{eq:switch}
 \st=\frac{g^{L+1}\sigma-1}{L+1},\qquad
 \kappa=L+\frac1{\st}.
\end{equation}
The inequalities defining \(L\) are equivalent to \(c/g\le\st\le c\).

\begin{theorem}\label{thm:main}
For every integer \(g\ge2\), rational \(x>1\) and fixed \(c/g<v\le c\),
\begin{equation}\label{eq:phase}
 \lim_{j\to\infty} F_x(vg^j\log a)=
 \begin{cases}
 L+1/v, & v\le\st,\\
 L+1+1/v, & v>\st .
 \end{cases}
\end{equation}
The limit points of \(F_x(t)\) as \(t\to\infty\) form exactly the interval
\([\kappa,\kappa+1]\), with
\[
 \liminf_{t\to\infty}F_x(t)=\kappa,\qquad
 \limsup_{t\to\infty}F_x(t)=\kappa+1 .
\]
\end{theorem}

At a common endpoint \(\sigma=s_{L+1}\) the two formulas for \(\kappa\)
agree, since \(L+g/c=(L+1)+1/c\). In fact, if \(b>1\) then \(\sigma\)
is irrational, as otherwise \(b^m=a^n\) for some positive integers
\(m,n\). Thus the only endpoint attained by a rational base is
\(\sigma=s_0=1\), when \(b=1\), \(L=0\) and \(\st=c\).

Multiplying \(v\) by \(g\) shifts \(j\) by one. Thus \(c/g<v\le c\)
represents a full period, and \(v=c/g\) has the value for \(v=c\) on
the preceding scale. For \(b>1\) the limit decreases to \(\kappa\)
at \(\st\), jumps to a right-hand limit of \(\kappa+1\), then decreases
to \(L+g/c\). For integer bases the jump occurs between scales, from
\(1/c\) at \(v=c\) to a right-hand limit of \(g/c\) at \(v=c/g\).
Formula~\eqref{eq:phase} is a pointwise limit in \(v\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=7.5cm,y=2.65cm,font=\small]
  \pgfmathsetmacro{\vstar}{(9*ln(1.5)/ln(3)-1)/2}
  \pgfmathsetmacro{\kap}{1+1/\vstar}
  \draw[->] (.60,1.72) -- (2.10,1.72) node[right] {\(v\)};
  \draw[->] (.60,1.72) -- (.60,3.04);
  \draw[gray,densely dotted] (.60,\kap) node[left,black] {\(\kappa\)} -- (\vstar,\kap)
    (.60,2.50) node[left,black] {\(5/2\)} -- (2,2.50)
    (.60,{\kap+1}) node[left,black] {\(\kappa+1\)} -- (\vstar,{\kap+1});
  \draw[gray,densely dotted] (2/3,1.72) -- (2/3,2.50)
    (2,1.72) -- (2,2.50) (\vstar,1.72) -- (\vstar,\kap);
  \draw[gray,dashed] (\vstar,\kap) -- (\vstar,{\kap+1});
  \foreach \v/\lab in {0.66667/{2/3},\vstar/{v_\ast},2/{2}}
    \draw (\v,1.72) -- ++(0,-.03) node[below] {\(\lab\)};
  \draw[ink,very thick,domain=0.66667:\vstar,samples=60] plot (\x,{1+1/\x});
  \draw[ink,very thick,domain=\vstar:2,samples=60] plot (\x,{2+1/\x});
  \node[ink] at (.91,2.31) {\(1+1/v\)};
  \node[ink] at (1.68,2.80) {\(2+1/v\)};
  \draw[ink,thick,fill=white] (2/3,2.5) circle (2.1pt);
  \draw[ink,thick,fill=white] (\vstar,{\kap+1}) circle (2.1pt);
  \fill[ink] (\vstar,\kap) circle (2.3pt) (2,2.5) circle (2.3pt);
\end{tikzpicture}
\caption{The fixed-phase limit \eqref{eq:phase} for \(g=3\) and \(x=3/2\).
The filled point at \(\st\) gives the limit at the switch.
The open point above it gives the right-hand limit. The open left
endpoint marks the choice of representative interval. The limit at
\(v=2/3\) equals that at \(v=2\).}
\label{fig:phase}
\end{figure}

\begin{corollary}\label{cor:exponents}
Let \(E_x^*(Q)=\min_{1\le q\le Q}E_x(q)\) for integral \(Q\ge1\).
The ordinary and uniform exponents satisfy
\[
 \omega=\limsup_{q\to\infty}\frac{-\log E_x(q)}{\log q}=\frac1\kappa,\qquad
 \widehat\omega=\liminf_{Q\to\infty}\frac{-\log E_x^*(Q)}{\log Q}=\frac1{\kappa+1}.
\]
In particular, \(\widehat\omega=\omega/(1+\omega)\).
\end{corollary}

On the first band \((2g-1)/g^2\le\sigma\le1\) one has \(L=0\) and
\(\omega=g\sigma-1\). In particular, integer bases give
\(\omega=g-1\) and \(\widehat\omega=(g-1)/g\).
For \(g=3\) and \(x=3/2\), the inequalities \(3^7<(3/2)^{27}\) and
\((3/2)^9<3^5\) put \(\sigma\) between \(s_2=7/27\) and \(s_1=5/9\).
Thus \(L=1\) and \(\kappa=1+2/(9\sigma-1)\), as in Figure~\ref{fig:phase}.

\paragraph{The infinite-dimensional setting.}
In \(c_0\) with the supremum norm, the finitely supported integer
sequences form a cobounded lattice \(\Lambda\)
\cite[Definition 1.7 and Example 1.11]{fsu}.
For \(\xi=(x^{-g^i})_{i\ge0}\), coordinatewise rounding gives
\(\min_{p\in\Lambda}\|\xi-p/q\|_\infty=E_x(q)/q\).
The standard height of \(p/q\) is its least denominator, which divides
\(q\). Here \(\operatorname{codiam}(\Lambda)=1/2\), by rounding and
considering the vector \((1/2,0,\ldots)\). Thus the general bound
\cite[Theorem 4.5, (4.3)]{fsu} gives \(E_x(q)\le1/2\) for every \(q\)
on letting the auxiliary error tend to zero.

\paragraph{One coordinate and several coordinates.}
For \(M=g^j\) and \(cM\log a/g<t\le cM\log a\) with \(t>\log a\),
every return has the form \(q=a^M n\) (Lemma~\ref{lem:div}). The next \(r\)
coordinates are \(nw_i\), where \(w_i=a^M x^{-Mg^i}\), \(1\le i\le r\).
For fixed \(r\) and \(\log q=O(M)\), Lemma~\ref{lem:finite} gives
\(\log n\ge rt-o(M)\) if all \(r\) nearest integers are positive.
For \(r=1\) this follows from Corvaja and Zannier
\cite[Main Theorem]{cz}, as we explain after the proof of the lemma.
Kumar and Thangadurai \cite[Theorem 1.1]{kt} treat simultaneous
approximation of \(\alpha_i n u\) with a common \(u\) in a finitely
generated multiplicative group, fixed \(\Q\)-linearly independent
algebraic coefficients \(\alpha_i\), and nonzero errors.
Here the ratios \(w_i/w_k\) for \(i\ne k\) vary with \(M\), and some
errors may vanish. The simultaneous bound lets us locate the first
coordinate that can be rounded to zero and hence the jump in
\eqref{eq:phase}.

\section{An initial segment forced by divisibility}

Write \(M=g^j\), \(A=a^M\), \(B=b^M\), \(X=x^M\), and \(H=\log A\).
We will also use arbitrary positive integers \(M\) in Section~\ref{sec:finite}.

\begin{lemma}\label{lem:div}
If \(t>\log a\), \(cH/g<t\), and \(E_x(q)\le\e^{-t}\), then \(A\mid q\).
Conversely \(A\mid q\) makes every coordinate through \(j\) integral.
\end{lemma}
\begin{proof}
At \(i=0\) the coordinate is \(qb/a\). Its distance to the nearest
integer is either zero or at least \(1/a\), so \(a\mid q\).
Suppose \(m=g^i\le M\), \(i\ge1\), and \(a^{m/g}\mid q\).
The denominator of \(q(b/a)^m\) divides \(a^{cm/g}\).
Any nonzero distance is at least \(a^{-cm/g}>\e^{-t}\).
Coprimality now gives \(a^m\mid q\). The converse follows immediately.
\end{proof}

For \(g=2\) the first scale \(j=0\) ends at \(t=\log a\),
so the next proposition starts at \(j=1\) in this case.

\begin{proposition}\label{prop:integer}
If \(b=1\), \(t>\log a\), and \(cH/g<t\le cH\), then \(R_a(t)=A\).
\end{proposition}
\begin{proof}
Lemma~\ref{lem:div} gives the lower bound. For \(q=A\), the first
coordinate after \(j\) equals \(a^{-cM}\le\e^{-t}\), and all later ones
are smaller. In particular, equality at the right endpoint belongs to
the current step. For \(cH<t\le cgH\) the same argument at
the next scale gives \(R_a(t)=A^g\).
\end{proof}

\section{The cost of positive nearest integers}\label{sec:finite}

\begin{lemma}\label{lem:finite}
Fix an integer \(r\ge0\) and \(C,\varepsilon>0\). For each positive
integer \(M\) put \(A=a^M\), \(B=b^M\), \(X=x^M\) and \(H=M\log a\).
For all sufficiently large \(M\), let \(q\in\N\) and \(t\in\mathbf R\) satisfy
\[
 A\mid q,\qquad \log q\le C H,\qquad 0<t\le cH .
\]
If \(h_i\) is a positive nearest integer to \(q/X^{g^i}\) and
\(\abs{q/X^{g^i}-h_i}\le\e^{-t}\) for every \(1\le i\le r\), then
\begin{equation}\label{eq:finite}
 H+rt\le\log q+\varepsilon H .
\end{equation}
The threshold may depend on \(g,a,b,r,C,\varepsilon\).
\end{lemma}

\begin{proof}
For \(r=0\) use divisibility. Otherwise suppose there is a sequence of
violations with \(M\to\infty\). Put \(\nu_i=g^i\), including \(\nu_0=1\),
and form rational vectors
\[
 z_0=q,\qquad z_i=h_i X^{\nu_i}\quad (1\le i\le r).
\]
All entries are nonzero. Since a positive nearest integer requires
\(q/X^{\nu_i}\ge1/2\), each \(z_i\le 2q\).
Multiplication by \(B^{\nu_r}\) clears all denominators.

Choose a rational subspace \(W\) of least dimension containing infinitely
many terms, and restrict to those terms. Every fixed proper subspace of
\(W\) contains only finitely many of them. Scan the coordinate forms on
\(W\) in order \(0,\ldots,r\), retaining a form precisely when it increases
their span. The retained indices \(I\) include zero, and their forms are
a basis of \(W^*\). Write \(d=|I|\) and identify \(W\) with \(\Q^I\).

If any index was omitted, let \(m\) be the largest such index. As a form
on \(W\), \(z_m\) is a fixed linear combination of the retained forms with
indices less than \(m\). Some coefficient, say that of \(z_i\), is nonzero.
Replacing \(z_i\) by \(z_m\) therefore gives another basis. There are at most
\(m\) omissions, and the last gap alone gives
\begin{equation}\label{eq:exchange}
 \nu_m-\nu_i\ge c g^{m-1}\ge cm\ge c(r+1-d).
\end{equation}
Here \(g^{m-1}\ge2^{m-1}\ge m\) for \(m\ge1\). With no omission
take \(m=i=0\), so the final bound holds with zero on both sides.

Take \(S\) to consist of infinity and the primes dividing \(ab\), with
\(\abs{p}_p=p^{-1}\). At infinity use \(z_0\) and \(z_k-z_0\) for
\(k\in I\setminus\{0\}\). At primes dividing \(b\) use the retained
coordinates. At primes dividing \(a\) use the exchanged basis.
All three families are fixed and linearly independent at their respective
places. Write \(D=\sum_{k\in I\setminus\{0\}}\nu_k\).
The three contributions to the product \(P\) of the absolute values
of the forms are at most
\[
 q\e^{-(d-1)t} X^D,\qquad B^D,\qquad A^{-1-D-(\nu_m-\nu_i)}.
\]
Indeed, \(\abs{z_k-z_0}\le X^{\nu_k}\e^{-t}\) for \(k>0\), and
\(\abs{h_k}_p\le1\) at every finite prime \(p\).
At the primes of \(a\), the initial factor of \(A^{-1}\) follows from
\(A\mid q\) when the initial form is retained. If this form is exchanged,
its weight \(1\) is replaced by \(\nu_m\). Thus by
\eqref{eq:exchange} and \(t\le cH\),
\begin{equation}\label{eq:product}
 P\le(q/A)\e^{-(d-1)t} A^{-(\nu_m-\nu_i)}
 \le(q/A)\e^{-rt}<\e^{-\varepsilon H}.
\end{equation}
This estimate permits zero real differences.

We use Schlickewei's theorem in the form of \cite[Theorem 2.3$'$]{bilu}. For \(d\ge2\),
a finite set \(S\) of places of \(\Q\) containing infinity, and \(d\)
independent algebraic linear forms at each place, the nonzero
\(S\)-integral vectors with \(P\le\HH(z)^{-\eta}\), for fixed \(\eta>0\),
lie in finitely many proper rational subspaces. Here
\(\HH(z)=\prod_v\max_{k\in I}\abs{z_k}_v\) is the projective height over
all places. Our retained vector is \(S\)-integral and
\(\HH(z)\le2qB^{\nu_r}\le\exp(C' H)\) for fixed \(C'>0\).
Taking \(\eta=\varepsilon/C'\) puts the retained vectors in finitely many
proper subspaces of \(\Q^I\). Pulling them back to \(W\) contradicts
its minimality.
For \(d=1\), the forms are fixed nonzero rational multiples of \(q\).
The product formula gives \(\prod_{v\in S}\abs{q}_v\ge1\), so \(P\)
is bounded below by a fixed positive constant. This also contradicts
\eqref{eq:product}.
\end{proof}

\paragraph{The case \(r=1\) via Corvaja and Zannier.}
Write \(q=An\) and \(w=A/X^g=(b^g/a^c)^M\). Along a sequence of
counterexamples with \(M\to\infty\) we would have
\(\log n+\varepsilon H<t\le cH\). Thus \(nw\) cannot be integral,
since that would force \(a^{cM}\mid n\). For large \(M\), \(nw\) is
within \(\e^{-t}<1/4\) of a positive integer. Doubling ensures that
\(2nw>1\) even if \(nw\) approaches \(1\) from below. Also \(2nw\)
is nonintegral, so its trace, equal to \(2nw\), excludes the pseudo-Pisot case.
The absolute Weil height \(H_{\rm W}(w)=\max(b^{gM},a^{cM})\)
satisfies \(\log H_{\rm W}(w)+\log(2n)=O(H)\). For a sufficiently
small fixed \(\eta>0\) we therefore have, eventually,
\[
 0<\dist{2nw}\le2\e^{-t}<2n^{-1}\e^{-\varepsilon H}
 < H_{\rm W}(w)^{-\eta}(2n)^{-1-\eta}.
\]
This contradicts \cite[Main Theorem, (1.1)]{cz} with multiplier \(2n\),
coefficient \(1\) and group generated by \(b^g/a^c\), since the \(w\)
are distinct and have degree one.

\section{The fixed-phase limit}\label{sec:phase}

Return to \(M=g^j\). The intervals \(cH/g<u\le cH\) partition a real
half-line. At scale \(H\), divisibility costs \(H\) in \(\log q\).
Each additional positive nearest integer costs approximately \(u\).
The next coordinate can be left to the decreasing tail as soon as
\(q/X^{g^{r+1}}\le\e^{-u}\).

\begin{lemma}\label{lem:upper}
For an integer \(r\ge0\) and real \(u>0\) satisfying
\begin{equation}\label{eq:tail}
 H+(r+1)u\le g^{r+1}\sigma H ,
\end{equation}
there exists \(q\ge1\) with \(E_x(q)\le\e^{-u}\) and \(\log q\le H+ru\).
\end{lemma}
\begin{proof}
For \(r=0\) take \(n=1\). Otherwise let \(y=(A/X^{g^i})_{1\le i\le r}\).
In the unit torus \((\mathbf R/\Z)^r\) consider the translates of
\([0,\e^{-u})^r\) by \(ky\) for \(0\le k\le\lfloor\e^{ru}\rfloor\).
Their total volume, counted with multiplicity, exceeds one. Two overlap,
so the positive difference \(n\) of their indices satisfies
\(n\le\e^{ru}\) and \(\dist{ny_i}<\e^{-u}\) for each \(i\).
This packing argument keeps the exact precision even at equality
in \eqref{eq:tail}. Now \(q=An\) gives exact initial coordinates,
and \eqref{eq:tail} bounds the first unused coordinate by \(\e^{-u}\).
All later coordinates are smaller.
\end{proof}

\begin{lemma}\label{lem:lower}
Fix \(\delta>0\) and an integer \(R\ge0\). For all sufficiently large \(u\) in \(cH/g\le u\le cH\),
let an integer \(0\le r\le R\) satisfy
\begin{equation}\label{eq:prev}
 g^{k+1}\sigma H\le H+(k+1)u\qquad (0\le k<r).
\end{equation}
Then every \(q\) with \(E_x(q)\le\e^{-(1+\delta)u}\) satisfies
\[
 H+ru\le\log q+\tfrac12\delta u .
\]
\end{lemma}
\begin{proof}
Lemma~\ref{lem:div} gives \(A\mid q\) since \((1+\delta)u>cH/g\).
For any \(k\le R\) for which the first \(k\) nearest integers after
\(j\) are positive, Lemma~\ref{lem:finite} at precision \(u\) gives
\begin{equation}\label{eq:induction}
 H+ku\le\log q+\frac{\delta c}{2g}H\le\log q+\tfrac12\delta u .
\end{equation}
Indeed if \(\log q>(1+ck)H\) this already holds, and otherwise we
can use \(C=1+ck\). There are finitely many \(k\), and \(H\ge u/c\).
This makes the threshold uniform over the required prefix lengths.

Starting with \(k=0\), suppose \(k<r\) and the next nearest integer is zero.
Then
\[
 \log q+(1+\delta)u\le g^{k+1}\sigma H\le H+(k+1)u ,
\]
contrary to \eqref{eq:induction}. A positive coordinate cannot have a
negative nearest integer. Induction proves positivity through \(r\), and
\eqref{eq:induction} finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For \(k<L\), the inequality \(\sigma\le s_L\le s_{k+1}\) implies
\[
 g^{k+1}\sigma H\le H+(k+1)cH/g\le H+(k+1)u.
\]
For \(r=L+1\), \(\sigma\ge s_{L+1}\) gives
\(g^{r+1}\sigma H\ge H+c(r+1)H\). For the remaining comparison use
\(g^{L+1}\sigma H=H+(L+1)\st H\).

Take \(R=L+1\) in Lemma~\ref{lem:lower}. With \(v=u/H\), choose
\(r\) in the two lemmas as follows.
\[
\begin{array}{c|ccc}
 &v<\st&v=\st&v>\st\\ \hline
 r\text{ in Lemma~\ref{lem:upper}} & L& L& L+1\\
 r\text{ in Lemma~\ref{lem:lower}} & L& L+1& L+1
\end{array}
\]
The upper bound gives a return at every sufficiently large precision, hence at
every positive precision. The two costs divided by \(u\) are \(L+1/v\)
on \([c/g,\st]\) and \(L+1+1/v\) on \([\st,c]\). Both lie in
\([\kappa,\kappa+1]\). For any fixed \(\delta>0\) and all large \(u\),
\[
 \log R_x(u)\le(\kappa+1)u,\qquad
 \log R_x((1+\delta)u)\ge(\kappa-\delta/2)u .
\]
Dividing by the respective precisions and letting \(\delta\downarrow0\)
bounds all limit points. In the middle column the lemmas apply at
different precisions, so their costs can differ by \(u\).

For the stronger assertion \eqref{eq:phase}, fix \(c/g<v\le c\),
put \(t=vH\), and take \(r=L\) if \(v\le\st\), \(r=L+1\) otherwise.
Use Lemma~\ref{lem:upper} with \(u=t\) and Lemma~\ref{lem:lower}
with \(u=t/(1+\delta)\). For sufficiently small fixed \(\delta>0\),
\(v/(1+\delta)>c/g\) and it lies on the same branch as \(v\).
At \(v=\st>c/g\) the upper bound uses the middle column and the lower
bound uses the left column. Hence for all large \(j\),
\[
 \frac1v+\frac{r-\delta/2}{1+\delta}
 \ \le\ F_x(t)\ \le\ \frac1v+r .
\]
Let \(\delta\downarrow0\). The closure of the two ranges is
\([\kappa,\kappa+1]\), since the outer values agree at \(L+g/c\)
when both branches occur. At either endpoint choice of \(\st\)
the single branch has the same closure. A diagonal sequence realizes
every point of this closure, proving all the assertions.
\end{proof}

\section{Inverting the first return}

\begin{proof}[Proof of Corollary~\ref{cor:exponents}]
Put \(K=\kappa+1\). Positivity of \(E_x(q)\) on each finite set gives
\(R_x(t)\to\infty\). For \(\lambda>1/\kappa\), the lower limit in
Theorem~\ref{thm:main} implies \(R_x(\lambda\log q)>q\) for all large
\(q\), so \(-\log E_x(q)<\lambda\log q\). Conversely, for
\(0<\lambda<1/\kappa\) there are arbitrarily large \(t\) with
\(\log R_x(t)\le t/\lambda\). Taking \(q=R_x(t)\) yields
\(-\log E_x(q)\ge t\ge\lambda\log q\).

For the uniform statement use the exact equivalence
\[
 t\le-\log E_x^*(Q)\quad\Longleftrightarrow\quad R_x(t)\le Q .
\]
When \(0<\lambda<1/K\), eventually \(R_x(\lambda\log Q)\le Q\).
For \(\lambda>1/K\) choose \(1/\lambda<\beta<K\), then arbitrarily large
\(t\) with \(\log R_x(t)\ge\beta t\). Set \(Q=R_x(t)-1\).
Eventually \(Q>1\) and
\(\log Q\ge\beta t-\log2\ge t/\lambda\). Hence
\(-\log E_x^*(Q)<t\le\lambda\log Q\), as required.
\end{proof}

\section{Scope of the formal verification}\label{sec:lean}

The Lean~4 theorem \decl{ReturnCertificate.geometric\_powers}
states Theorem~\ref{thm:main} and both limits in Corollary~\ref{cor:exponents}
directly in terms of \(g,a,b\). The statement in
\decl{ReturnReview/Challenge.lean} covers every integer \(g\ge2\),
including the switching phase.
In the namespace \decl{LacunaryReturn}, \decl{Base.returns} and \decl{returnTime\_le}
establish attainment and minimality, respectively.
The declarations \decl{integerReturnTime} and \decl{integerNext} give
Proposition~\ref{prop:integer} and the next step. The result \decl{firstBand}
gives the first-band formula for \(\omega\).
The theorem \decl{exactExponents} gives the lower and upper limits of
\(F_x\) and the two exponent formulas in Corollary~\ref{cor:exponents}.
The identity for \(\widehat\omega\) is \decl{exponentRelation}.
The theorem \decl{fixedPhase} proves \eqref{eq:phase}, and
\decl{phasePeriodic}, \decl{phaseJump} and \decl{integerJump} describe the
period and the jump. The independent proof of \decl{clusterInterval} uses
the liminf and limsup estimates and monotonicity of \(\log R_x\).
The theorem \decl{clusterSequence} realizes each value by a sequence of
real precisions tending to infinity.

The declaration \decl{Base.prefixNearest} states Lemma~\ref{lem:finite}.
Its proof uses \decl{Base.prefixBound}, which employs
an ultrafilter on the indices of the counterexamples. A fixed rational
relation counts as a dependence if the set of indices where it holds
belongs to the ultrafilter. The declarations \decl{select\_exchange}
and \decl{Base.product\_bound} implement the exchange and estimate
\eqref{eq:product}. After clearing denominators by an \(S\)-unit, the
proof applies the affine subspace theorem over \(\Q\) in Ralf Stephan's
library \cite{stephan}. If the indices for which the vector lies in a
finite union of proper subspaces form a set in the ultrafilter, the same
holds for one of those subspaces, contradicting independence.

Lemmas~\ref{lem:upper} and~\ref{lem:lower} correspond to \decl{Base.upperBound} and
\decl{Base.lowerBound}. For the packing step, \decl{simultaneous\_real\_strict}
uses a finite grid. For an integer
\(K\ge1\) set \(N=\lceil K\e^u\rceil\). Then each multiple occupies \(K^r\) cells of
the \(N^r\)-cell grid by shifting it independently by
\(0,1/N,\ldots,(K-1)/N\) in each coordinate. For large \(K\),
\((N/K)^r<\lfloor\e^{ru}\rfloor+1\), so two different indices yield
points in the same cell. Their positive difference \(n\) satisfies
\(\dist{ny_i}<1/N+(K-1)/N=K/N\le\e^{-u}\), which suffices for a return.

The code uses Lean \decl{4.35.0-rc3} and \href{https://github.com/leanprover-community/mathlib4/tree/5e0c4e5239cb0a2d86d68a884bf52cfd963fce22}{mathlib \decl{5e0c4e5}}.
The proofs and build instructions are in the repository\par\nopagebreak
\noindent
\href{https://github.com/ixixi/lacunary-simultaneous-approximation/tree/paper-20261224}{\nolinkurl{github.com/ixixi/lacunary-simultaneous-approximation}}.

\paragraph{Use of AI.}
OpenAI Codex developed the argument from a supplied proof proposal,
wrote and tested the Lean proofs, and drafted, reviewed and revised the text.
Comments from Gemini informed the revision.

\end{document}